\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable}
\usepackage{url}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bellman's lost-in-a-forest problem for every right triangle},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\title{Bellman's lost-in-a-forest problem for every right triangle}
\author{Vamshi Jandhyala}
\date{1 January 2027. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
A hiker is lost in a forest of known shape and size but unknown position and orientation. Bellman asked for the
shortest path that is certain to reach the boundary. For a convex forest this is the shortest curve that cannot be
placed in its interior by a rigid motion; one may allow rotations and translations only, or reflections too. We
determine both escape lengths of every right triangle, as functions of the smaller acute angle $t$. With reflections
allowed this is, to our knowledge, the first exact answer for any scalene triangle. Without reflections, a manuscript
posted the day before this note claims every triangle by a procedure carried out one shape at a time; here the right
triangles are given by explicit formulas across the whole family, and the two agree to 40 digits for the 3-4-5
triangle. The answer is given piecewise, by explicit algebraic systems with
certified root selection, on finitely many ranges of $k=\tan t$, separated by 47 changes of prescription whose locations are
bracketed by rationals; on the central reflection range $[k_-,k_+]\subset(.36315,.37151)$ it is instead an explicit
absolutely convergent series of values of finite linear programs, and no optimal path is given there. Closed forms include $(3\sqrt2-\sqrt6)/2$ for the
$30$-$60$-$90$ triangle without reflections, $3k/\sqrt{9k^2+1}$ for $.78498\le k\le1$ without reflections and
$3/\sqrt{9+k^2}$ for $.9695\le k\le 1$ with them (hypotenuse one). Outside the central reflection range every lower bound comes from one projection lemma
and a finite measure on rotations, and every upper bound is an explicit path whose escape is checked at all rotations.
The proof is computer-assisted: every range but the central one is certified in interval arithmetic, the
central one by exact integer witnesses, and the whole was checked a second
time by independent code that shares nothing with the first; the identification of the two systems at 13 of the
changes and a family of tangent identities are checked only by high-precision numerics. Three generic lemmas behind the certificates (the support test,
the interpolation step and the summation-by-parts bound) are proved in Lean~4.
\end{abstract}

\section{The problem}

Bellman~\cite{Bellman} asked in 1956 for the shortest path guaranteed to lead out of a forest whose shape and size are
known when the starting point and the direction are not. For a convex forest $K$ the answer is the escape length
$E(K)$: the infimum of the lengths of curves that do not fit in the interior of $K$ under any rigid motion. Two
conventions are in use. With direct motions (rotations and translations) one obtains $E_+$; if the hiker may also be
mirrored one obtains $E_{\rm both}\ge E_+$. Finch and Wetzel~\cite{FW} surveyed the problem in 2004 and wrote that
nothing seemed to be known for nonequilateral triangles. Since then the equilateral triangle (Coulton and
Movshovich~\cite{CM}), isosceles triangles with base angles in $[45^\circ,60^\circ]$ (Movshovich and
Wetzel~\cite{MW}, Movshovich~\cite{Mov}) and the golden gnomon (Temerev and Doria~\cite{TD}) have been settled; the
isosceles right triangle with legs one has $E=3/\sqrt5$, the $45^\circ$ case being due to Movshovich~\cite{Mov} (see~\cite[p.~431]{MW}). Deng computed numerical escape paths for general
triangles~\cite{Deng1} and quadrilaterals~\cite{Deng2}, and claims all isosceles triangles~\cite{Deng3}; two of
the paths below already occur there for isosceles triangles: his equal zigzag $C_3=3T/\sqrt{1+9T^2}$ and his
steep zigzag, which after normalisation and with his $K_0$ replaced by $R$ is the path $P$
of~\eqref{eq:PWZ} (\cite{Deng3}, Section~2.8). Every right
triangle other than the isosceles one is scalene, so outside all of these. For an isosceles triangle the two
conventions agree, since its mirror image is a rotated copy; for a scalene triangle they need not. A numerical engine by Algur~\cite{Algur} lists the $30$-$60$-$90$ triangle with the value
$(3\sqrt2-\sqrt6)/2$ at hypotenuse one as a numerical candidate, without a lower bound, and Bossert~\cite{Bossert} certified $\sqrt3\le E_+\le1.793321$ for that triangle at
hypotenuse two. Wichiramala and
Panraksa~\cite{WP} prove that a $30$-$60$-$90$ triangle with hypotenuse $(3+4\sqrt3)/9$ covers every unit arc, with
a certified margin: the copy scaled down by $1.0048$ still covers. Any arc shorter than $9(1.0048)/(3+4\sqrt3)$
therefore fits in the interior of the triangle with hypotenuse one, after a rigid motion that may reflect, so
$E_{\rm both}(1/\sqrt3)\ge 9(1.0048)/(3+4\sqrt3)\approx0.91086$; our value $0.911849\ldots$ is consistent with this.

Concurrently, an anonymous manuscript~\cite{Kumori}, posted on 31 December 2026 with its computations, claims $E_+$
for every triangle, with all minimising paths: for scalene triangles by an effective procedure that decides one shape
at a time, and by explicit laws on the isosceles triangles. It does not treat reflections. We found it on 1 January
2027, the day this note was released, after this work was complete, and have not checked it beyond one comparison:
for the 3-4-5 triangle its Theorem ``Seven pieces'' (in its section on that triangle) encloses $E_+$ in
$(4.57191409805850283729816166058399226120032614,\ \ldots615)$ at hypotenuse $5$, that is
$E_+/5=0.9143828196117005674596323321167984522401\ldots$, and Table~\ref{tab:direct} at $k=3/4$ (two arcs with
tangent segments) gives $0.9143828196117005674596323321167984522401\ldots$ at hypotenuse one: the same 40
significant digits, from the same construction. Our $E_+$ for right triangles is therefore, in substance,
covered by that claim; what this note adds there is the explicit piecewise form across the whole family.

This note gives both escape lengths of every right triangle. Let the hypotenuse be one and let $t\in(0,\pi/4]$ be the smaller acute angle.
Write
\[
 k=\tan t,\quad s=\sin t,\quad c=\cos t,\quad q=sc=\frac{k}{1+k^2},\quad r=\frac1k,\quad R=k+\frac1k .
\]
Reflecting the whole configuration shows that both handednesses of the forest give the same $E_+$.
Figure~\ref{fig:paths} shows six of the answers: each shortest escape path is drawn in its triangle at the rotation
where it comes nearest to fitting, touching all three sides. Some are polygonal, others contain circular arcs, and
the shape of the path changes many times as $k$ grows; the theorem below describes all of them, except on the
central reflection range, where it gives the value only.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_paths.pdf}
\caption{Shortest escape paths (red) for six right triangles with hypotenuse one, without reflections (top) and
with them (bottom), each at its tightest rotation, with the escape length. Dots mark the ends of the path.}
\label{fig:paths}
\end{figure}

\section{Results}

\begin{theorem}[computer-assisted]\label{thm:main}
For every $k\in(0,1]$ the escape lengths $E_+(k)$ and $E_{\rm both}(k)$ of the right triangle with hypotenuse one and
smaller angle $\arctan k$ are given by Tables~\ref{tab:direct} and~\ref{tab:both}. On each range listed other than the
central reflection range $[k_-,k_+]$, the length is
the stated expression in quantities defined by an explicit system of algebraic and trigonometric equations, with the
root selected by a certified enclosure; each such system is given in the supplementary proof section named in the
last column. At each change of prescription, both adjacent prescriptions give the same value. On the central reflection
range $[k_-,k_+]$ the theorem gives the value only, as the series~\eqref{eq:series}, and no optimal path.
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{2.8cm}p{7.0cm}p{5.0cm}@{}}
\toprule
Range of $k$ & $E_+$ & Path and proof section \\
\midrule
$(0,.23321]$ & $q\,[p+j+B-A+(A-H)/c+a-d+(b-a)/c]$ & two families D0, D1 (thin.md) \\
$[.23321,.34695]$ & $q\,[p+j+J+\mu+\nu+B-A]$ & modes $-1$ to $5$ (direct.md) \\
$[.34695,.4564164]$ & $q$ times a sum of masses and band lengths & modes $5$ to $11$ (middle.md) \\
$[.4564164,.5100242]$ & $q\,(p+j+J+|\mu|+|\xi|)$ & modes $11$ to $18$ (insert.md) \\
$[.5100242,.51134]$ & as above, then in original units & modes $18$ to $21$ (bridge.md) \\
$[.51134,k_c]$ & $p+c\cos\gamma+s(\beta-\alpha)$ & one right arc (slope.md, lower.md) \\
$[k_c,1/\sqrt3]$ & $2\sqrt{y^2+z^2}+\sqrt{(1-rz-2y)^2+z^2}$, $y=1-c$ & unequal zigzag (lower.md) \\
$[1/\sqrt3,k_0]$ & $L(a,b,b-t)$ & two corners and two arcs (direct.md, RT2) \\
$[k_0,k_*]$ & $L(a,b,0)$ & two arcs with tangent segments \\
$[k_*,1]$ & $3/\sqrt{9+r^2}=3k/\sqrt{9k^2+1}$ & equal zigzag \\
\bottomrule
\end{tabular}
\caption{Direct motions. Here $L(a,b,w)=\cos a+\frac2R\bigl[b-a-\sin b+\sin a-k(\cos a-\cos b)-2(w-\sin w)\bigr]$,
$k_c\in(.558464244842,.558464248658)$, $k_0\in(.67079057799,.67079057800)$, and $k_*\in(.78497785869,.78497785870)$
is the root of $11+3l^2=9(1+l^2)^{3/2}$ with $l=1/(3k)$.}
\label{tab:direct}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{2.8cm}p{7.0cm}p{5.0cm}@{}}
\toprule
Range of $k$ & $E_{\rm both}$ & Path and proof section \\
\midrule
$(0,.35274]$ & $2q\,(p+J+b-d)$ & S, then modes 0 to 3 (thin.md, middle.md) \\
$[.35274,k_-]$ & $2q\,(p+J+S_0)$ & modes 3, 1, 0, 2, sign $+$ (overlap.md) \\
$[k_-,k_+]$ & series~\eqref{eq:series} & central.md \\
$[k_+,.38026]$ & $2q\,(p+J+S_0)$ & modes 2, 0, 1, 3, sign $-$ (overlap.md) \\
$[.38026,k_{45}]$ & $2q\,(p+J+b-d)$ & mode 4 (middle.md) \\
$[k_{45},k_{56}]$ & $2q\,[p+J+j-d+(b-a)/c]$ & mode 5 \\
$[k_{56},k_{67}]$ & $2q\,[p+J+(b-a)/c]$ & mode 6 \\
$[k_{67},k_{78}]$ & $2q\,[p+J+(b-a)/c]$, other system & mode 7 \\
$[k_{78},.46822]$ & $2\,[p+cA+s(b-a)]$ & cap (caps.md) \\
$[.46822,.627]$ & $2\,[p+cA+s(b-a)]$, with $p=\tfrac12-\cos a$ and $A=\cos b-k(\sin b-\sin a)$ & symmetric cap (both.md) \\
$[.627,.66156]$ & as above & cap (caps.md) \\
$[.66156,.9695]$ & $C$, then $P$, $W$, $Z$, see~\eqref{eq:PWZ} & high.md \\
$[.9695,1]$ & $Z=3/\sqrt{9+k^2}$ & three equal segments (high.md) \\
\bottomrule
\end{tabular}
\caption{Reflections allowed. $k_\pm$ are the zeros of $\tan i$ on the two mode 2 branches,
$k_-\in(.363156988,.363156989)$, $k_+\in(.371504084,.371504085)$; $k_{45}\approx.404206923$,
$k_{56}\approx.406680923$, $k_{67}\approx.46789913$ are defined by equations in middle.md, and
$k_{78}\in(.46821319246,.46821319247)$ in caps.md.}
\label{tab:both}
\end{table}

On the high reflection range, with $R=k+1/k$,
\begin{equation}\label{eq:PWZ}
 P=\Bigl(1+\Bigl(\tfrac{\sqrt{4R^2-9}-R}{3}\Bigr)^2\Bigr)^{-1/2},\qquad
 W=\sqrt{D^2+Y^2},\qquad Z=\frac3{\sqrt{9+k^2}},
\end{equation}
where $D=\sqrt{1+m^2}/(1+km)$, $Y=4/R+(m-4/R)D$ and $m$ is the unique stationary point of $W$ in $(.10,.14)$; $C$ is a
cap with one circular arc. The answer is $C$, then $P$, $W$, $Z$, with switches in
\[
 (.662644564,.662644565),\quad(.711452419,.711452420),\quad(.966238253,.966238254).
\]
$P$ is a path of three segments, $W$ of four, $Z$ of three equal segments.

On the central reflection range define, for $m=200\cdot2^j$, the finite linear program $L_m$ of
Section~\ref{sec:central}. Then
\begin{equation}\label{eq:series}
 E_{\rm both}=2q\Bigl[L_{200}-\sum_{j\ge0}\bigl(L_{200\cdot2^j}-L_{200\cdot2^{j+1}}\bigr)\Bigr],\qquad
 \frac{2qL_m}{1+1/(8m^2)}\le E_{\rm both}\le 2qL_m ,
\end{equation}
with every difference nonnegative. The series holds on all of $[.36315,.37151]$, overlapping the two outer formulas.

\paragraph{Special values.} At $k=1$ both conventions give $3/\sqrt{10}$, which is $3/\sqrt5$ for legs one,
Movshovich's value~\cite{Mov} (see~\cite[p.~431]{MW}). At $t=30^\circ$ the unequal zigzag and the two-arc construction meet, and
\[
 E_+\bigl(1/\sqrt3\bigr)=\frac{3\sqrt2-\sqrt6}{2}=0.89657547\ldots\quad\text{(hypotenuse one)},
\]
confirming the candidate of~\cite{Algur}; at hypotenuse two this is $3\sqrt2-\sqrt6=1.7931509\ldots$, inside
the bounds of~\cite{Bossert}. With reflections, $E_{\rm both}(1/\sqrt3)=0.911849\ldots$ (symmetric cap).

\paragraph{Changes of prescription.} Without reflections there are 28 changes: $k\approx.0558097$ (thin.md), the 22 switches
of Table~\ref{tab:switches}, $k\approx.52026165$ (slope.md), and $k_c$, $1/\sqrt3$, $k_0$, $k_*$. With reflections
there are 19: three below $.35274$ ($k\approx.27827583$, $.28625583$, $.34719009$), six in overlap.md, the two joins
$k_\pm$ with the central series, $k_{45},k_{56},k_{67},k_{78}$, $k_s\in(.49649901103,.49649901105)$ in
both.md, and the three high switches. Range endpoints that are not listed (.23321, .51134, .5203, .35274, .38026,
.46822, .627, .66156, .9695) are interior points of a single prescription, where two proof sections overlap.
Each change of prescription is the unique zero, inside a rational bracket, of an explicit function (a weight, a length, an angular gap, or the difference of two competing lengths); the proof
sections give the functions and the brackets.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rll@{}}
\toprule
Mode & Bracket (lower end) & Event as $k$ increases \\
\midrule
0&.2332126&left arc opposite a right corner begins\\
1&.2477968&right arc of scaled radius $1/c$ ends\\
2&.2985671&left terminal segment begins\\
3&.3245519&right terminal segment begins\\
4&.3422306&right unit arc ends\\
5&.3433567&left unit arc ends\\
6&.3469502&first right unit arc begins\\
7&.3567654&second left arc of radius $1/s$ begins\\
8&.3653307&second right unit arc begins\\
9&.4195069&upper left arc ends\\
10&.4250244&top segment begins\\
11&.4439978&first right unit arc ends\\
12&.456416557&unit arc interrupts left arc\\
13&.468592032&one right corner splits into two\\
14&.468981974&arc of radius $1-s$ between corners begins\\
15&.473964466&lower left arc of radius $1/s$ ends\\
16&.485237014&right unit arc ends\\
17&.487251767&last left arc of radius $1/s$ ends\\
18&.507226518&right arc of radius $1-s$ ends\\
19&.5100242134&right arc of radius $1/c$ begins\\
20&.5112915219&left unit arc ends; a segment drops\\
21&.5113345180&mass at $\pi/2+t$ vanishes; a segment drops\\
\bottomrule
\end{tabular}
\caption{Direct switches on $[.23321,.51134]$. Brackets have width $10^{-7}$ for modes 0 to 11 and $10^{-9}$ for
12 to 18; the last three are $(.5100242134,.5100242136)$, $(.5112915219,.5112915222)$, $(.5113345180,.5113345182)$.
Scaled radii are radii after every coordinate is divided by $q=sc$.}
\label{tab:switches}
\end{table}

\section{The method}\label{sec:method}

\subsection{The support test}

Rotate the outer normals of the triangle, scaled by the lengths of the opposite sides, clockwise by $u$. With
$P_0=(1,k)$, $Q_0=(-1,r)$, $N_0=(0,-R)$ in the natural normalisation, let $G(u)$ be the sum of the supports
$h_\gamma(n)=\max_{x\in\gamma}x\cdot n$ of a curve $\gamma$ at the three rotated vectors. Since the three vectors sum to
zero and two of them are independent, translations equalise the three slacks, and $\gamma$ fits in the interior of
the rotated triangle exactly when $G(u)<1$ after the triangle's own normalisation. Hence $\gamma$ is an escape path for
direct motions if and only if $G(u)\ge1$ for every $u$, and for both conventions if moreover the same holds for the
mirror image. This is the right-triangle specialisation of Deng's support criterion for triangles~\cite[Theorem~4]{Deng1},
and the analogue of the criterion of Temerev and Doria for the golden gnomon~\cite[Lemma~3.2]{TD}; in the present
normalisation it is proved in Lean (Section~\ref{sec:lean}).
Figure~\ref{fig:support} shows the test for one path: $G$ stays at or above one, and equals one on the rotations
where the path touches all three sides at once.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_support.pdf}
\caption{The support test for the direct path at $k=.5$. Left: at a tightest rotation the path touches all three
sides (two contacts coincide at the upper end). Right: the support sum $G(u)$ over all rotations; it never drops below
one, so no rotated copy fits inside.}
\label{fig:support}
\end{figure}

\subsection{Lower bounds: the projection lemma}

Let $\gamma$ be a curve, take a finite noncollinear sample of its points, and let $x_1,\dots$ be the sample's convex hull
vertices. A shortest open tour of these vertices, each visited once, is no longer than $\gamma$. It has no crossing
edges, so every prefix of the tour is a contiguous block of hull vertices with the current vertex at an end. Take the
first prefix whose exterior normal arcs have a union of length at least $\pi$, and let $V$ be its last vertex. The
unchanged end of the previous union is the normal of the hull edge joining the two groups of vertices on either side
of $V$; it separates the groups, and its antipode lies in the normal arc of $V$. Rotate so that this separating normal
points down. Reading the tour from its two ends towards $V$ gives two lists, one on each side, and each list supports
the directions from up to down on its own side: up is assigned to $V$, down to the list's bottom vertex, and every other
direction to a supporting vertex, ties broken by the earliest occurrence in the list (which decides only whether an
endpoint of an interval belongs to it). The exact down direction may be split between the two bottom vertices, which
have equal height. By the block property the directions assigned to a prefix that excludes $V$ form an interval; at
the first inclusion of the bottom vertex it is a terminal interval, whose directions are called early, the others late.

Place nonnegative masses on rotations; at each chosen rotation the three tests contribute forces, the weighted normal
vectors, at the vertices assigned to them. Put $V$ at the origin and let $W$ be the total mass. If the sample escapes,
the support sum is at least one at every rotation, so $\sum_iF_i\cdot x_i\ge W$. If every prefix of either list that
excludes $V$ has force sum of norm at most $M$, then on each list
\begin{equation}\label{eq:sbp}
 \sum_i F_i\cdot x_i=\sum_{i<n}\Bigl(\sum_{j\le i}F_j\Bigr)\cdot(x_i-x_{i+1}),\qquad x_n=0,
\end{equation}
is at most $M$ times the list's length, and the two lists together form the tour. Hence $W\le M\ell$ for the tour
length $\ell$, also for integrated masses (angular densities). A finite sample of an escape path need not escape, so
for an arbitrary rectifiable escape path $\gamma$ of length $\ell$ take a finite noncollinear $\varepsilon$-net of it:
its support sum is at least that of $\gamma$ minus $(1/c+1/s+R)\varepsilon$, the sum of the norms of the three
vectors, so the same argument gives $W\,[1-(1/c+1/s+R)\varepsilon]\le M\ell$, and letting $\varepsilon\to0$ gives
$E\ge W/M$. A collinear curve shorter than one fits on an interior segment parallel to the hypotenuse, so it does not
escape.
Ordered support visits, summation by parts over chronological prefixes and the block structure of an optimal tour are
already used by Deng~\cite[Lemma~3, Section~2.4.2]{Deng3}, \cite[Lemma~2.7, Proposition~3.3]{Deng4} and Temerev and
Doria~\cite[Lemma~4.4, Appendix~A]{TD}; what is new here is the answer for the right triangles and the measures that
prove it. The order of traversal enters only through which
intervals are permitted: a prefix without the down direction contains only early directions, and a prefix with it
contains all early directions. The lower bound therefore splits into a few cases according to which of the
directions $t$ (and, near $k=.51$, $t/2$) are early, and each case is a finite list of norm conditions.

\subsection{Upper bounds and matching}

For each range other than the central one, the proof section gives a path made of segments and circular arcs and a
measure on rotations. The
measure's force intervals are unit tangents of the path at the corresponding points, so~\eqref{eq:sbp} holds with
equality and the total mass equals the length. Both are determined by the same system of equations, which is solved
with a certified enclosure. Escape of the path is checked at every rotation. Between consecutive events (a normal
passing an edge normal or entering an arc of smooth normals) the three supports are attained at a fixed triple of
points $y_1,y_2,y_3$ of the path, and $g(u)=\sum_j y_j\cdot n_j(u)$, with $n_j(u)$ the three rotated vectors, is a
sinusoid equal to $G$ on the gap. For a fixed triple and a gap $[a,b]$ with $b-a<\pi$ there is the identity
\[
 g(u)=\frac{\sin(b-u)}{\sin(b-a)}\,g(a)+\frac{\sin(u-a)}{\sin(b-a)}\,g(b),
 \qquad \frac{\sin(b-u)+\sin(u-a)}{\sin(b-a)}\ge1 ,
\]
with nonnegative coefficients, so $g(a),g(b)\ge1$ gives $g\ge1$ on the gap, and $G\ge g\ge1$ there. Only the
witness condition is needed: a fixed triple of path points whose sinusoid is at least one at both ends of the gap,
since $G\ge g$ everywhere; the triple need not attain the supports. On gaps outside the intervals of smooth normals
the certificates take the triple that attains the three supports on the whole gap; elsewhere they check the witness
condition directly. (For the support sum $G$ itself, with maximising points that change, the inequality goes the
other way, because support functions are sublinear.) On rotations where a support moves smoothly along a contact arc, $G\ge1$ is proved separately on each
smooth interval, by exact identities where $G=1$ and by explicit inequalities elsewhere.

\subsection{The central reflection range}\label{sec:central}

Near $k=.367$ the two reflected families of active rotations overlap and no finite description of the optimal
contact pattern was obtained. Instead, with $M=(\pi/2+t)/2$, $a=\cos M$, $b=\sin M$ and the grid
$\mathcal W_m=\{i/m:|i|\le m/8\}$, take nonnegative variables $p,J,\nu_w$, put $U=\sum\nu_w$, $V=\sum w\nu_w$ and
\[
 \begin{gathered}
 r=(c(J+aU+bV),\,p+sJ+c(bU-aV)),\qquad R=r+(sp+J)(c,-s),\\
 F=(qp+2cJ+2bU+2aV,\,c^2p).
 \end{gathered}
\]
$L_m$ is the maximum of $B=p+J+\sum_w\sqrt{1+w^2}\,\nu_w$ subject to $x+zy\le\sqrt{1+z^2}$ and $zx+y\le\sqrt{1+z^2}$
for $(x,y)\in\{r,R,F\}$, $z\in\{0,1/m,\dots,1\}$, and, for $z\in\mathcal W_m$,
\[
 (a-bz)R_x+(b+az)R_y+\sum_w\bigl[(w-z)_++s(-w-z)_+\bigr]\nu_w\le\sqrt{1+z^2}.
\]
$L_m$ is the value of a relaxation of the dual of a finite path problem with three families of rows (rotations $0$,
$\pi/2+t$ and the band $\pi+v$, $v=M+\arctan w$), so $D_m\le L_m\le(1+1/(8m^2))D_m$ where $D_m$ is the exact dual value;
$L_m$ decreases and $D_m$ increases with refinement. Uniform estimates certified by integer witnesses with linear
interpolation in $k$ show that the other rotations and traversal orders change nothing, which gives
\eqref{eq:series}. At $k=.3673$, $m=800$: $.697733225497\le E_{\rm both}\le.697733361774$.

\section{Verification}\label{sec:verify}

\subsection{The certificates}

Every range other than the central one was certified in interval (ball) arithmetic as follows; the central range
is certified by the integer witnesses of Section~\ref{sec:central}. Per range, the certificate (i) encloses the solution of the
system on small $k$-boxes by a Krawczyk test, (ii) checks that all lengths, masses and angular gaps have the required
signs, (iii) checks escape at every rotation by the interpolation above, with exact identities on contact arcs,
(iv) checks the norm conditions of the projection lemma for every permitted interval, and (v) checks that the
answer is below a bound valid for the orders with an early $t$ (scaled $2.18$, $2.14$ near $k=.5$), which are handled
by separate measures. At each change of prescription a window of width $10^{-7}$ or $10^{-9}$ is certified separately: the
switch function changes sign once (certified derivative), both branches are certified on their sides with only the
switch quantity relaxed, and the two systems are identified at the switch. On the high reflection range the measure
is interpolated multilinearly between integer corner weights on boxes in $(k,f,g)$, and the norm conditions are
proved on each box from its corners.

\subsection{An independent second check}

The proofs and the first certificates were produced in four rounds by one model (see the declaration). Each range was
then checked a second time by code written from the proof text alone, sharing no code with the first certificates;
the first certificates' tables of weights were used only as data, and every inequality was rechecked. The second check
re-derived the common reduction and the projection lemma by hand; rebuilt every system and solved it at high
precision (path length equal to the claimed answer to at least 30 digits, every piece positive, adjacent modes
agreeing at each switch); and recertified every range with its own Krawczyk, escape and lower-bound code (the central
range by independently implemented linear programs and a verification of the supplied integer witnesses), subject to the two exceptions stated at the end of this section.
Its 74 checks are rerun by one script; each result file is validated mechanically against a schema of the verdicts it must
contain (every verdict true, every certified count positive, every control failing, and the certified $k$-boxes of each sweep tiling its range except exactly at the switch windows), and a
consolidated record lists the final exit status and validation of every check. Counts of accepted boxes are in the
release; on the direct range $[.23321,.51134]$ alone there are 26{,}464 certified
$k$-boxes and 22 switch windows, all passing.

The second check found one error and repaired it. In the high reflection range, for small $f$ in case C, a
coefficient in the first certificate's force table was wrong: for left slots 1--3 the force sum is
$S=(1/2+f(1+Rz),\,\dots)$, and the table omitted the $f$ that $p=1/2+f-h$ contributes to its $x$-component. With the
correct coefficient the original measure proves less than $P$ for every $f>0$ in the strip $k\in[.661,.714]$,
$f\in[0,.012]$, so for that strip the first certificate (high.md and local.py in the release) does not prove the
theorem, and the proof is the repaired measure of the second check. It keeps the measure at $f=0$ and changes only
its slopes in $f$, to $-.03$, $.09$, $.09$, $-.09$, $-.09$ for the weights $h$, $p$, $w$, $W_1$, $T$; its total mass is
then at least $1-.03f$. On the four permitted intervals that are tight at $f=0$ the squared excess
$|S|^2-M^2(1-.03f)^2$ vanishes at $f=0$; the slopes were chosen by a linear program so that its derivative in $f$ at
$f=0$ is negative on $[.661,.714]$. The repaired measure is certified on 59{,}199 boxes: on every box and permitted
interval $|S|^2\le M^2(1-.03f)^2$, and on the four tight intervals the certificate divides the squared excess by $f$
exactly and shows the quotient negative on the box. It also found that
its own first-order box test was too weak on one box next to the near-equal threshold region of case A, and replaced
it by a polarised corner test: after multiplying by $k$, every quantity is multi-affine in seven slot variables, so
its diagonal values are convex combinations of corner values.

Two kinds of step are not certified, and the theorem depends on them. At 13 switches (five in middle.md, two in
direct.md and the six of overlap.md) the identification of the two systems at the switch rests on the hand reduction
written out for that switch in its proof section; the second check confirmed each reduction numerically, by
50-digit Newton solves of the outgoing system with every incoming equation below $10^{-40}$ at the mapped point,
against $10^{-6}$ at a control point, and certified that the mapped point lies in the uniqueness box of the next
mode. A Newton residual is evidence, not a proof that the mapped point solves the next system. The tight-family
identities of direct.md and middle.md (each suffix of forces with norm one equals a named unit tangent, by the
definitions or modulo an integer combination of the system's equations) were tested at 16 random points off the
solution at 60 digits, with all residuals at most $1.1\times10^{-60}$, the working precision (direct.md: 96
components; middle.md: 106), and every control above $3\times10^{-5}$. These are random-point identity tests of analytic expressions, not symbolic proofs.
All other identities are proved exactly. In the interval certificates every rational and transcendental constant
enters as an exact ball: a first version of the second check let the code generator round constants such as
$81/2500$ and $\pi$ to binary floats, and every result was recomputed after that was corrected.

Every check was run with controls that must fail: a stronger target, a shifted threshold, a wrong coefficient, a
dropped ordering rule. All controls fail as intended.

\subsection{Lean}\label{sec:lean}

The certified numerics are not formalised: interval subdivisions of this size are a computation, not a proof that a
proof assistant should replay. Lean~4 with Mathlib proves the three generic lemmas that every certificate uses, with
the standard axioms only, in the file \path{lean/LeanProofs/BellmanRightTriangle.lean}:
\begin{itemize}
\item \texttt{fits\_iff}: for the open right triangle with legs $a,b>0$ and a compact nonempty set $K$, a rotated copy
of $K$ has a translate inside the triangle if and only if its weighted support sum is below $ab$;
\item \texttt{sine\_interp}: if $f(u)=A\cos u+B\sin u$ satisfies $f(a)\ge1$ and $f(b)\ge1$ with $0<b-a<\pi$, then
$f\ge1$ on $[a,b]$;
\item \texttt{mass\_le\_length}: in a real inner product space, if every prefix sum of forces $F_0,\dots,F_{n-1}$ has
norm at most one and $x_n=0$, then $\sum_i F_i\cdot x_i\le\sum_{i<n}\lVert x_i-x_{i+1}\rVert$, the finite form
of~\eqref{eq:sbp}.
\end{itemize}
The reduction from rectifiable curves to finite tours, the early and late classification of directions, and every
statement about a particular range are not formalised.

\section*{Reproduction}

Everything is in the folder \path{bellman-forest-right-triangles} of \url{https://github.com/jvvk/mathematics}
(tag \path{bellman-forest-right-triangles-v1}): for each range the proof section, the first certificate and its log
(\path{verify/certificates}, one folder per round, with the entry points listed in the folder's README; Python~3 with NumPy and SciPy), the
independent check with its result files, logs and full record (\path{verify/independent}, python-flint and mpmath;
\path{run_all.sh} reruns every certification, about 13 hours on one core, and \path{run_all.sh}~\texttt{report} writes the
consolidated status record), and the Lean project
(\path{lean}).

\section*{Acknowledgement and use of AI}

The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found every formula, path and measure, wrote
the proof sections and the first certificates, in four rounds, and refereed the draft. Anthropic's Claude (Opus 5.5) wrote the independent check, found and
repaired the error described above, wrote the Lean, and drafted the text. The concurrent manuscript~\cite{Kumori}
was not used. The author is responsible for the content.

\end{document}